\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={The sharp homogenization constant for Gaussian vectors},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\lab}{H_{\mathrm{lab}}}
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\Poi}{Poi}
\newcommand{\kap}{\kappa}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\title{The sharp homogenization constant for Gaussian vectors}
\author{Christopher D. Long}
\date{3 January 2027}
\maketitle

\begin{abstract}
Consider two lists of Gaussian laws on $\mathbb R^d$. How much can the total variation distance between their products increase if each list is replaced by independent draws from its average law? We prove that the sharp factor over all finite lists is $(1+\pi/e)/2$ in every dimension, including for singular covariances. For three or more sources the factor is at most $1.0778$, even when each draw reveals its source. The new cases are two, three and four sources. For two sources we compare two copies of a Gaussian experiment with one copy and its reversal. Ordering coordinates by their scale ratios reduces the comparison to a finite check in four variables and a bound by Wallis integrals. For three and four sources we give a phase constraint that survives summation over coordinates. The proof is computer-assisted.
\end{abstract}

\section{Sampling with replacement}

Suppose that, under one hypothesis, the observations have laws $P_1,\ldots,P_n$, and under the other they have laws $Q_1,\ldots,Q_n$. One design samples each source once. A second design chooses a source uniformly and independently for each of $n$ draws. All observations are conditionally independent given the source indices. A repeat can help distinguish the hypotheses, even though some sources go unobserved. We ask for the largest possible gain in testing advantage.

Write $\TV(P,Q)=\sup_A|P(A)-Q(A)|$. With equal prior probabilities the optimal probability of correct classification is $(1+\TV(P,Q))/2$. Let $\bar P=n^{-1}\sum_iP_i$ and define $\bar Q$ likewise. The distances for the two designs are
\[
 D=\TV\left(\bigotimes_{i=1}^nP_i,\bigotimes_{i=1}^nQ_i\right),
 \qquad H=\TV(\bar P^{\otimes n},\bar Q^{\otimes n}).
\]
Write $\lab$ for the distance in the second design when each observation includes its sampled index. Forgetting the indices gives $H\le\lab$. The averages in $H$ are mixtures of laws.

\begin{theorem}\label{main}
Fix $d\ge1$. For Gaussian laws $P_i,Q_i$ on $\R^d$ with arbitrary means and covariance matrices,
\[
 H\le\lab\le\frac{1+\pi/\e}{2}D,\qquad
 \lab\le1.0778D\quad\text{if }n\ge3 .
\]
Over all finite lists in this dimension,
\[
 \inf_{H>0}\frac DH=\inf_{\lab>0}\frac D{\lab}
 =\frac{2\e}{\e+\pi}=0.9277611105\ldots .
\]
Both infima are approached with two sources. Neither is attained.
\end{theorem}

Kontorovich studied the Bernoulli problem \cite{ber}, proved a universal comparison on arbitrary measurable spaces \cite{tv}, and characterized the corresponding property for $f$-divergences \cite{fd}. The class of experiments matters. For instance, resampling erasure experiments can yield amplification approaching $14/9$ \cite{ep}. The earlier Gaussian paper \cite[Theorem~1]{scalar} proves Theorem~\ref{main} on the line and the $1.0778$ estimate in all dimensions for $n\ge5$. It leaves the vector problem for $2\le n\le4$ open \cite[p.~9]{scalar}. These are the cases treated here. We do not determine the optimal factors at fixed lengths $n\ge3$.

For one pair $(P,Q)$ put
\[
 F=\TV(P^{\otimes2},Q^{\otimes2}),\qquad
 G=\TV(P\otimes Q,Q\otimes P),\qquad \kap=\pi/\e .
\]
The following comparison is the main step for two sources.
\begin{theorem}\label{copies}
For Gaussian laws on $\R^d$, $F\le\kap G$, strictly if $P\ne Q$. The factor $\kap$ is sharp in each dimension.
\end{theorem}

One might try to prove Theorem~\ref{copies} by adjoining scalar coordinates and bounding every incremental ratio by $\kap$. The obstruction comes early. Even in the order we use, the second coordinate requires a separate estimate for its mean shift. We first change its scale with zero mean shift, where we can prove a stronger bound. The decrease of $F-\kap G$ during this stage exceeds the possible increases from the mean shift and the third coordinate combined. All later coordinates admit a uniform estimate.

\paragraph{Reduction of Theorem~\ref{main}.}
At $n=2$, conditioning on the four possible index words gives
$\lab=(F_1+2D+F_2)/4$. The energy inequality $G_1+G_2\le2D$ holds for any two pairs \cite[Lemma~3]{scalar}. Indeed, let $X_i=\mathrm d(P_i-Q_i)/\mathrm d(P_i+Q_i)$ under $(P_i+Q_i)/2$, independently. Then $D=\E|X_1+X_2|$ and $G_i=\E|X_i-X_i'|$ for independent copies. If $A,B$ are the distribution functions of $X_1,-X_2$, integration of the indicators separating two points gives $2D-G_1-G_2=2\int_{\R}(A-B)^2$. Theorem~\ref{copies} now gives the strict bound for $D>0$. For $n=1$ the distances agree. The remaining new cases follow from Proposition~\ref{middle} below, since $1.0778<(1+\kap)/2$.

For sharpness take $P=N(0,1)$, $Q=N(0,\e^{2s})$ with variance in the second slot. Use $(P,Q)$ and a translate of $(Q,P)$ by $M$. Then $D=G$ and $\lab=(F+G)/2$. A threshold at $M/2$ recovers the indices with error tending to zero as $M\to\infty$, so $H\to\lab$. The right derivatives at $s=0$ are $F'(0+)=2/\e$ and $G'(0+)=2/\pi$ by the normal scale score \cite[Section~2]{scalar}. Let $s\downarrow0$ after taking the translation limit. Appending independent standard normals with the same law on both sides preserves the distances. This also proves sharpness in Theorem~\ref{copies}.

\section{An ordered path of Gaussian experiments}\label{path}

Two Gaussian laws with different affine supports are mutually singular, since the intersection is null for at least one of the laws. In that case $F=G=1$. For equal supports we may restrict to the common support. Dimension zero gives identical laws. Otherwise whitening one covariance and rotating to diagonalize the other makes both laws products in a common coordinate system. These operations preserve $F,G$.

For scalar densities $p_j,q_j$ define the transform
\[
 z_j(\xi)=\int_{\R}\sqrt{p_jq_j}\,
 \exp\left(\frac{\ii\xi}{2}\log\frac{p_j}{q_j}\right)\dd x,
 \qquad Z=\prod_j z_j,\qquad
 \dd\nu=\frac{\dd\xi}{\pi(1+\xi^2)} .
\]
Integrating a transform against $\nu$ gives the overlap $\int\min(p,q)$, by the characteristic function of the Cauchy law. Products multiply transforms and reversal conjugates them \cite{tv,scalar}. Thus
\begin{equation}\label{fg}
 F=\int_{\R}(1-\Re Z^2)\dd\nu,\qquad
 G=\int_{\R}(1-|Z|^2)\dd\nu .
\end{equation}
For standard deviations $\sigma_j,\tau_j$ and mean difference $m_j$ put
\[
 s_j=\log(\tau_j/\sigma_j),\quad b_j=\frac{m_j^2}{4\sigma_j\tau_j},\quad
 C_j=\cosh s_j,\quad T_j=\tanh s_j,\quad B_j=C_j(1+\ii\xi T_j).
\]
Completing the square as in \cite[Section~3]{scalar}, now retaining the sign of $s_j$, gives
\begin{equation}\label{transform}
 z_j^2=B_j^{-1}\exp\left(\ii\xi s_j-b_j\frac{1+\xi^2}{B_j}\right).
\end{equation}

Order the coordinates by decreasing $|s_j|$. Introduce each coordinate $k$ first by increasing $|s_k|$ from zero with its prescribed sign and $b_k=0$, then by increasing $b_k$ from zero. The formulas depend only on these parameters, which can be varied independently. Omit identical coordinates.

\begin{lemma}\label{direction}
On the interior of either nonconstant stage, $G$ increases and
\begin{equation}\label{derivative}
 \rho:=\frac{\mathrm dF}{\mathrm dG}
 =\frac{\int_{\R}\Re(Z^2/B_k)\dd\xi}
 {\int_{\R}|Z|^2\Re(1/B_k)\dd\xi}.
\end{equation}
For $T_k=0$ on a shift stage one has $\rho\le1$.
\end{lemma}
\begin{proof}
Differentiating in $b_k$ cancels $1+\xi^2$ in \eqref{fg}, giving the numerator and denominator of \eqref{derivative} divided by $\pi$. For $b_k=0$,
\[
 \partial_{s_k}\log z_k^2
 =\ii\xi-\frac{\sinh s_k+\ii\xi\cosh s_k}{B_k}
 =-\frac{(1+\xi^2)\sinh s_k}{B_k}.
\]
Differentiation in $|s_k|$ therefore adds the common factor $\sinh|s_k|$. For nonzero active scale the integrands in \eqref{derivative} are locally uniformly $O((1+\xi^2)^{-1})$. At zero scale and positive shift there is Gaussian decay and $B_k=1$. The denominator is positive. Integrate first on compact subintervals of each stage and pass to the endpoints by dominated convergence in \eqref{fg}. This avoids any derivative assumption at the identical pair.
\end{proof}

For distinct nonsingular laws $F<1$. Thus it suffices to consider paths with final $G\le1/\kap$, and the same bound then holds throughout. The first active coordinate gives $F-\kap G<0$ by \cite[Lemma~4]{scalar}. We can leave all zero-scale coordinates until the end by Lemma~\ref{direction}. For every nonzero scale set
\[
 A_j=\frac{b_j}{C_j\sinh^2 s_j}.
\]
Let $\Delta_k$ denote the increase of $G$ on the scale stage alone of coordinate $k$.

\section{Why only the second coordinate needs a box search}

For $m\ge0$ define
\[
 I_m(A)=\int_0^{\pi/2}\cos^m\theta\,\e^{-A\sin^2\theta}\dd\theta,
 \qquad R_k(A)=I_{k-1}(A)/I_k(A).
\]
\begin{lemma}\label{wallis}
When the $k$th coordinate has nonzero scale, $\rho\le R_k(A_k)$. This upper bound decreases with $A_k$ and with $k$.
\end{lemma}
\begin{proof}
Take the modulus in the numerator of \eqref{derivative} and put $\eta=|T_k|\xi$. The resulting ratio is the mean of $\sqrt{1+\eta^2}$ under weight $|Z|^2/(1+\eta^2)$. Up to a constant independent of $\eta$, with $r_j=|T_j/T_k|\ge1$,
\[
 |Z|^2\ \propto\
 \prod_{j=1}^k(1+r_j^2\eta^2)^{-1/2}
 \exp\left(-A_j\frac{r_j^2\eta^2}{1+r_j^2\eta^2}\right).
\]
Divide this product by $(1+\eta^2)^{-k/2}\exp(-A_k\eta^2/(1+\eta^2))$. The quotient decreases in $|\eta|$. Removing a decreasing factor raises the mean of an increasing function, by the sign of their covariance. Substitute $\eta=\tan\theta$ to obtain the claim. Increasing $A_k$ or $k$ multiplies the angular weight by another decreasing factor.
\end{proof}

In particular $R_4(0)=32/(9\pi)<\kap$, whereas $R_3(0)=3\pi/8>\kap$. The latter excess has a useful integral bound.

\begin{lemma}\label{third}
The third coordinate increases $F-\kap G$ by at most $0.049\Delta_2$.
\end{lemma}
\begin{proof}
The scale increase $\Delta_3$ is at most $\Delta_2$. Indeed in \eqref{fg} the loss of overlap for the smaller scale is pointwise smaller, and the extra second-coordinate multiplier is at most one. Put $C=C_3$ at the final scale. Since $|Z(\xi)|^2\le |Z(0)|^2\le(C_1C_2C_3)^{-1}$, we have $C^3\le(1-1/\kap)^{-1}$ and $C<1.951$.

On the scale stage the integrand of $\partial_{b_3}G$ decreases as $|s_3|$ grows, by \eqref{transform} with $b_3=0$. At the final scale it decreases further with $b_3$. Integrating the factor $\sinh |s_3|$ in Lemma~\ref{direction} gives $\Delta_3\ge(C-1)\partial_{b_3}G$ throughout the shift stage. Hence $\mathrm dG/\mathrm dA_3\le C(C+1)\Delta_3$. By Lemma~\ref{wallis} the total increase is at most
\begin{equation}\label{cost}
 \left[R_3(0)-\kap+1.951\cdot2.951
 \int_0^\infty (R_3(A)-\kap)_+\dd A\right]\Delta_2 .
\end{equation}
Here $x_+=\max(x,0)$. The bracket is below $0.04826$. For a rational check, expand the exponential in $I_m$ starting with $\pi/4$ for $m=2$ and $2/3$ for $m=3$. Successive terms have ratio $-A(2i-1)/(i(2i+m))$ for $i\ge1$ by the beta integral. On $[0,1/2]$ take degree 10 above and degree 9 below. These bounds give $R_3(1/2)<\kap$. Use 256 equal left rectangles up to $1/2$ and monotonicity thereafter. The exact inequalities, including rational bounds from Machin's formula and the exponential series, are checked in \texttt{anc/constants.py}.
\end{proof}

\section{The second coordinate}\label{second}

Interchanging the laws if necessary, assume $T_2>0$. Put
\[
 T=|T_1|,\qquad c=T_2/T,\qquad \varepsilon=\operatorname{sign}(T_1),
 \qquad a=A_1,\qquad b=A_2 .
\]
Thus $0<c\le1$. The letters $a,b$ here denote the rescaled shifts. Define $g(t)=\artanh(t)/t$ with $g(0)=1$ and
\begin{equation}\label{phasey}
 y=cg(cT)+\frac{cb}{1-c^2T^2}
   +\varepsilon\left(g(T)+\frac{a}{1-T^2}\right).
\end{equation}
Let $\Gamma_k$ denote a gamma variable of shape $k$ and rate one. For independent counts $L\sim\Poi(a)$ and $K\sim\Poi(b)$ let $f_{ij}$ be the density of
\[
 \varepsilon\Gamma_{i+L}+c\Gamma_{j+K}
\]
with conditionally independent gammas. A gamma of shape zero denotes zero.

\begin{lemma}\label{density}
Set $u_d=d^2\eta^2/(1+d^2\eta^2)$ and
\[
 W=\frac{\exp(-a u_1-b u_c)}{\sqrt{1+\eta^2}(1+c^2\eta^2)},\qquad
 V=\frac{W}{\sqrt{1+c^2\eta^2}},\qquad M=\int_{\R}V\dd\eta .
\]
Then $\rho=N/M$, where $N=2\pi f_{12}(y)$. Moreover $N\le\int_{\R}W\dd\eta$.
\end{lemma}
\begin{proof}
In \eqref{derivative} put $\eta=T\xi$. For signed $v\ne0$ and $B=1+\ii v\xi$ use
\[
 (1+\xi^2)/B=\big(2-B-(1-v^2)/B\big)/v^2.
\]
After cancelling common positive constants, the numerator integrates $\e^{\ii\eta y}$ times the product of the two factors
\[
 (1+\ii d\eta)^{-k}\exp\{A[(1+\ii d\eta)^{-1}-1]\},
 \quad (d,k,A)=(\varepsilon,1,a),(c,2,b).
\]
Each is the Fourier transform, with negative sign, of a scaled Poisson mixture of gammas. Their product has modulus $W$, which is integrable. Fourier inversion gives $N$. Taking the real part of $1/B_2$ instead of its modulus supplies the extra factor in $V$.
\end{proof}

Here and below a bound for all $y$ means that the density may be evaluated at any real argument independently of \eqref{phasey}.

\begin{lemma}[Finite comparison]\label{finite}
The following inequalities hold.
\begin{enumerate}
\item For $\varepsilon=1$, $\rho\le1.10$ for all $y$.
\item For $\varepsilon=-1$, $b=0$, $y\le c-1-a$, one has $\rho\le1.10$. If also $c\ge0.05$ and $a\le0.16$, then $\rho\le1.01$.
\item For $\varepsilon=-1$, $c\ge0.85$ and $a\le0.16$, one has $\rho\le1.217$ for all $y$.
\item For $\varepsilon=-1$, $G\le1/\kap$ and $y$ given by \eqref{phasey}, if $\rho>\kap$, then
\[
 c\ge0.85,\quad a\le0.16,\quad\Delta_2\ge0.155,\quad G\ge0.5 .
\]
If in addition $G<0.66$, then $\rho\le\kap+0.005$.
\end{enumerate}
\end{lemma}
Section~\ref{finiteproof} gives the computer-assisted proof. We first explain how the four tests fit together.

\begin{proof}[Proof of Theorem~\ref{copies}]
On the second scale stage $b=0$. For opposite signs, $cg(cT)-g(T)\le c-1$ by the power series for $g$, so the second test applies. If the shift stage never has $\rho>\kap$, the two stages together decrease $F-\kap G$ by at least $(\kap-1.10)\Delta_2$.

Otherwise the fourth test applies somewhere. The quantities $c,a,\Delta_2$ are fixed throughout this shift stage. As $G$ increases, the total increase of $F-\kap G$ there is at most
\begin{equation}\label{excess}
 E_*:=0.005(0.66-0.5)+(1.217-\kap)(1/\kap-0.66)
\end{equation}
by the last two tests. The scale stage has already saved at least
$(\kap-1.01)\Delta_2-0.09\delta$, where $\delta$ is the increase of $G$ up to $c=0.05$.

For an unshifted coordinate with $|\tanh s|=v$ the reversed distance is
$G_0(v)=2\arcsin(v)/\pi$ by \cite[Appendix~A]{scalar}. The first coordinate alone gives $G\ge G_0(T)$, and $\Delta_2\le G_0(T)$ since $T_2\le T$. Thus $T<0.98$ throughout the search, and $T>0.23$ in the exceptional case. Indeed $G_0(0.98)>1/\kap$ and $G_0(0.23)<0.155$.

For $u=0.049$ the second overlap loss up to the early cutoff is at most
\[
 1-\sqrt{\frac{1-u^2}{1+u^2\xi^2}}
 \le\min\left(1,\frac{u^2(1+\xi^2)}{2(1-u^2)}\right).
\]
Use the first overlap bound $\min(1,1/(0.23|\xi|))$ and split the positive axis at $5$ and $30$. Integration against $\nu$ gives
\[
 \delta\le\frac2\pi\left[
 \frac{u^2}{2(1-u^2)}\left(5+\frac{\log 6}{0.23}\right)
 +\frac{1}{2\cdot0.23\cdot30^2}\right]<0.012 .
\]
Consequently the net decrease divided by $\Delta_2$ is at least
\[
 \min\left(\kap-1.10,\ \kap-1.01-
 \frac{E_*+0.09\cdot0.012}{0.155}\right)>0.052 .
\]
This more than covers Lemma~\ref{third}. Lemma~\ref{wallis} handles every later nonzero scale. Lemma~\ref{direction} handles pure shifts, including lists with fewer than two nonzero scales. The strict initial inequality therefore persists.
\end{proof}

\paragraph{Why the shift needs a separate estimate.}
Take $\varepsilon=-1$, $c=1$, $T=3/4$, $a=0$ and $b=1/5$. Then $y=16/35$. The overlap $1-G$ is at least $(1-T)\e^{-y}>0.158$, by bounding the shift factor from below and integrating the unshifted product in \eqref{fg}. Thus $G<1/\kap$. Integrating against the first exponential and keeping $K=0,1,2$ gives
\[
 f_{12}(y)\ge\e^{-b-y}\sum_{k=0}^2\frac{b^k}{k!}
 \sum_{j=0}^{k+1}\frac{y^j}{j!\,2^{k+2-j}} .
\]
With $\eta=\tan\theta$, the quadratic Taylor bound on $\exp(-b\sin^2\theta)$ gives $M\le(\pi/2)(1-b/4+b^2/16)$. Using degree five below for both negative exponentials gives $\rho>1.175>\kap$. The incremental inequality really can fail inside the range of interest.

\section{Verification of the finite comparison}\label{finiteproof}

We give the bounds underlying the recursive tests so that the finite part can be checked separately from the path argument. The programs and exact inputs are in \cite{code}. Each successful test covers its entire closed box. If no test succeeds, the program divides a side at its midpoint and checks both children. Depth exhaustion aborts the run.

\subsection{Reducing the domain}

The ratio $\int W/M$ is the expectation of $\sqrt{1+c^2\eta^2}$ under normalized $V$. It decreases in $a,b$ by the same covariance argument as in Lemma~\ref{wallis}. At zero shifts it increases in $c$, since after scaling by $c$ the only varying factor in the weight at $v=c\eta$ is proportional to $(c^2+v^2)^{-1/2}$. The ratio of this factor at a larger $c$ to that at a smaller $c$ increases with $|v|$.

\begin{center}
\begin{tabular}{cccc}
\toprule
Cutoff $l$ & Shift cutoff $A$ & Upper bound at $(l,0,0)$ & Target\\
\midrule
0.065 & 3.2 & 1.09843 & 1.10\\
0.24 & 1.75 & 1.15446 & $\kap$\\
\bottomrule
\end{tabular}
\end{center}
For each row the checker also proves the target on the faces $(c,A,0),(c,0,A)$ for $l\le c\le1$. This leaves $[l,1]\times[0,A]^2$. The first row is used for the $1.10$ bounds, the second for the last two tests. The $1.01$ test starts separately at $c=0.05$. In the fourth test include $0\le T\le0.98$. Shared cutoffs are identical binary numbers on adjoining regions. Independent thresholds are enlarged for domain coverage or tightened for acceptance.

For the fourth test we need lower bounds on $G$ and $\Delta_2$. At squared frequency $X$ define
\[
 h(t,A,X)=\sqrt{\frac{1-t^2}{1+Xt^2}}\,
 \exp\left(-\frac{At^2(1+X)}{(1-t^2)(1+Xt^2)}\right).
\]
This is the squared transform modulus and decreases in all three arguments. Average over $\xi=\tan\theta$ for uniform $\theta\in[0,\pi/2]$ and put $X=\xi^2$. Then
\[
 G=1-\E[h(T,a,X)h(cT,b,X)],\quad
 \Delta_2=\E[h(T,a,X)(1-h(cT,0,X))].
\]
Use 400 equal angular intervals. For $G$ use the lower parameter corner and left endpoints in the overlap. For $\Delta_2$ minimize the two factors separately, using right and left endpoints respectively, and discard the final cell. A box above the cap needs no further test. If the four exceptional conditions are certified, accept at $G\ge0.66$ by the third test, or use target $\kap+0.005$ below that threshold. Otherwise use target $\kap$.

\subsection{Bounding the density}

The densities $f_{12}$ are log-concave. Each summand before reflection is a scaled noncentral chi-square with at least two degrees of freedom \cite[Theorem~1]{yu}. Convolution preserves log concavity \cite[Theorem~7]{prekopa}. To see the first fact directly, the shape $k+\Poi(a)$ density on $x>0$ is proportional to
\[
 \e^{-x}x^{k-1}H_k(ax),\qquad
 H_k(z)=\sum_{i\ge0}\frac{z^i}{i!(k+i-1)!}.
\]
The logarithmic derivative $H_k'/H_k$ is the mean of $1/(k+i)$ with probabilities proportional to these terms. It decreases as $z$ increases, by monotone likelihood ratios.

Since $c f_{12}'=f_{11}-f_{12}$, two evaluations suffice to verify a bracket $[l,r]$ with positive derivative at $l$ and negative derivative at $r$. The left log tangent gives the global bound
\[
 f_{12}(l)\exp\big((r-l) f_{12}'(l)/f_{12}(l)\big).
\]
For the second test on a box, use the ray ending at $c_+-1-a_-$. If the center density has nonnegative derivative there, evaluate it there. Otherwise use the global bound. Subscripts $-,+$ denote lower and upper endpoints.

For negative sign, first fix the two integer shapes. Denote this density without Poisson shifts by $p_{ij}$. Partial fractions give
\[
 (1+c)p_{ij}=p_{i,j-1}+c p_{i-1,j}.
\]
The boundary entries are one-sided gamma densities, with the right-hand convention at zero. Mix with the two Poisson weights. Truncation starts only when the first omitted probability is below $10^{-13}$ and later ratios are at most $1/2$. Every conditional density is bounded by one by convolution with the unit exponential. An allowance of $10^{-12}$ covers both tails. For an argument interval containing zero the checker uses the value at zero and a Lipschitz bound $20$, since the basic difference of exponentials has density slopes of magnitude at most $1/[c(1+c)]$ on the tested domain.

For positive sign a unit exponential is the sum of a geometric number of scale-$c$ exponentials, with success probability $c$. Thus $f_{1j}$ mixes scale-$c$ gammas of shapes $1+j+i$ with probabilities $p_i$ given by
\[
 H(z)=\sum_{i\ge0}p_i z^i
 =\frac{c}{1-dz}\exp\left\{a\left(\frac{cz}{1-dz}-1\right)+b(z-1)\right\},
 \qquad d=1-c .
\]
Equate coefficients in $H'=H[d/(1-dz)+ac/(1-dz)^2+b]$. Once $i>y/c$, the conditional densities decrease in $i$. Stop when the larger current density is below $10^{-13}$ and use that the remaining probability is at most one.

\subsection{Enclosing variation over a box}

At fixed $y$ write $s_d=\sqrt{u_d}$ and $E=|\eta|/\sqrt{1+c^2\eta^2}$. The absolute first derivatives of the Fourier integrand of $N$ in order $a,b,c$ are bounded by $W$ times
\[
 s_1,\qquad s_c,\qquad 2E+b|\eta|/(1+c^2\eta^2).
\]
These follow by logarithmic differentiation. For the first three tests add the integral of each bound times the corresponding half width to the center upper bound for $N$, valid uniformly in the allowed $y$. Compare with the target times $M$ at the upper corner, where $M$ is smallest.

For the fourth test use a second-order remainder. At the center, in order $a,b,c,y$, the derivatives of $N/(2\pi)$ are
\[
 f_{22}-f_{12},\quad f_{13}-f_{12},\quad
 \frac{2(f_{13}-f_{12})+b(f_{14}-f_{13})}{c},\quad
 \frac{f_{11}-f_{12}}c .
\]
For example $c\partial_c$ on the second gamma factor multiplies it by
$2(w-1)+b(w^2-w)$ with $w=(1+\ii c\eta)^{-1}$. The derivatives of $M$ are obtained by integrating $-V$ times
\[
 u_1,\qquad u_c,\qquad u_c[3+2b(1-u_c)]/c .
\]

The following table gives bounds for second derivatives of the integrands in the first three variables. Multiply the weight by the product of the two indicated entries of the vector, adding the listed terms inside the weight for $bc$ and $cc$.
\begin{center}
\begin{tabular}{cccc}
\toprule
Weight & Vector in order $a,b,c$ & Extra $bc$ & Extra $cc$\\
\midrule
$W$ & $(s_1,s_c,(2+b)E)$ & $E$ & $(2+2b)E^2$\\
$V$ & $(u_1,u_c,(3+2b)u_c/c)$ & $2u_c/c$ & $(3+6b)u_c/c^2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the extra terms bound the second logarithmic derivatives, using $\partial_c u_c=2u_c(1-u_c)/c$. For a mixed derivative with $y$ multiply the corresponding first bound for $N$ by $|\eta|$. For the pure derivative use
$c^2 f_{12}''=f_{10}-2f_{11}+f_{12}$ almost everywhere. The densities on the right lie in $[0,1]$. The first derivative is continuous and Lipschitz with constant $2/c^2$, also across zero. This step avoids a divergent absolute second moment.

Put $S=cT$, $Q=(1-S^2)^{-1}$, $R=(1-T^2)^{-1}$ and use the minus sign in \eqref{phasey}. The center derivatives are
\begin{align*}
 y_a&=-R,\qquad y_b=cQ,\qquad y_c=Q+b(Q+2S^2Q^2),\\
 y_T&=c^2g'(S)+2c^2bSQ^2-g'(T)-2aTR^2.
\end{align*}
For absolute second-derivative bounds take upper endpoints below, with $L=2SQ^2+b(6SQ^2+8S^3Q^3)$.
\begin{align*}
 |y_{cc}|&\le TL,& |y_{cT}|&\le cL,& |y_{cb}|&\le Q+2S^2Q^2,\\
 |y_{bT}|&\le2c^2SQ^2,& |y_{aT}|&\le2TR^2.
\end{align*}
The remaining nonzero entry satisfies
\[
 |y_{TT}|\le\max\{c^3[2Q^2+b(2Q^2+8S^2Q^3)],\
                         2R^2+a(2R^2+8T^2R^3)\}.
\]
The two contributions have opposite signs. Crucially,
$0\le g''(t)\le2/(1-t^2)^2$ by comparing $2i(2i-1)/(2i+1)$ with $2i$ in the series. The factor two cannot simply be dropped.

Let $h_i$ be the four half widths and $R_y=\frac12\sum_{i,j}\sup|y_{ij}|h_i h_j$ using these bounds. Set $h_y=\sum_i |y_i|h_i+R_y$. For target $K_*$ expand $K_*M-N$ in independent variables $a,b,c,y$. Substitute the linear part of $y$ before taking absolute values of linear coefficients. Subtract their absolute contributions, $|N_y|R_y$, and the quadratic bounds from the table and the $y$ derivatives with radii $(h_a,h_b,h_c,h_y)$. A positive lower bound certifies the box.

\subsection{Integration and rounding}\label{arithmetic}

For upper bounds integrate on $\eta\ge0$ and double by symmetry. Use increasing knots proposed by $\sinh(ih)$, with $h=0.02$ or $0.002$, ending at $H_*>4000$. Only their ordering and coverage matter. Take $W,V$ at the lower parameter corner and left endpoint, and the increasing factors $s_d,u_d,E$ at upper arguments, using the lower $c$ for $E$ and inverse powers of $c$. On a cell $[l,r]$ bound $\eta/(1+c^2\eta^2)$ by $\min(r/(1+c^2l^2),1/(2c))$. Beyond $H_*$ use $V\le W\le c^{-2}\eta^{-3}$, integrating also with the factor $\eta$ for mixed derivatives.

For $M$ and its first derivatives substitute $\eta=\sinh u$. The infinite trapezoidal sum has step $1/16$ and we retain $|u|\le20$. For $|\Im u|\le\pi/4$ and $0.0499\le d\le1$, $w_d=1+d^2\sinh^2u$ satisfies $\Re w_d\ge1/2$, hence $|1-1/w_d|\le1$. For $|x|=|\Re u|\ge5$ also $|w_d|\ge d^2\e^{2|x|}/5$. The transformed integrand has factor $w_c^{-3/2}$. The exponential is bounded by $\e^{6.41}$ and each derivative multiplier by $320$. These bounds give an integral of the modulus below $10^8$ on every horizontal line in the strip. By \cite[Theorem~5.1]{trap} the discretization error is at most $2\cdot10^8/(\e^{8\pi^2}-1)$. On the real tails the exponential is at most one. The geometric sum of the omitted samples is bounded by
\[
 \frac{2\cdot320\cdot5^{3/2}\e^{-60}}
 {16(0.0499)^3(1-\e^{-3/16})}.
\]
Both errors together fit within $10^{-13}$ per integral.

The checker uses binary64 centers and absolute radii under round-to-nearest, gradual underflow, correctly rounded basic arithmetic and square root, with contraction disabled. It adds $2\cdot10^{-15}(|v|+r)+10^{-290}$ to the radius after a basic operation with center $v$ and propagated radius $r$. The radius formulas have fewer than ten operations with unit roundoff $2^{-53}$. For division by $y\pm s$ require $|y|>2s$ and propagate $(r_x+|x/y|s)/(|y|-s)$. For square root use $r_x/\sqrt{x}$ when $x>r_x$.

MPFR at 80 bits supplies the quadrature nodes, inverse hyperbolic tangent and small exponential values. For the remaining exponentials divide the center by 32, use degree 12 on $[-7/32,1/32]$ and square five times. The series remainder is below $10^{-18}$ before squaring. The absolute sum of terms is below $1.25$ and the reduced value exceeds $0.80$. Even 40 roundings before squaring cost less than $7\cdot10^{-15}$ in absolute error. Allow relative error $5\cdot10^{-12}+2r_x$ with $r_x<0.001$. Further numerical details are in \cite{code}.

\paragraph{Completion of Lemma~\ref{finite}.}
The five routines in \texttt{two/verify.cpp} returned success. The face search visited 346 intervals. In the order of the four assertions the searches visited $38\,697$, $292$, $77\,947$ and $1\,584\,107$ boxes. Every root is covered by its accepted leaves, including common boundaries. Together with the monotonicity reductions this proves Lemma~\ref{finite}.

\section{Three and four sources}\label{vectorsec}

\begin{proposition}\label{middle}
For $n=3,4$ and Gaussian pairs in any finite dimension, $\lab\le1.0778D$.
\end{proposition}

The proof uses the integral corrections of \cite[Sections~3--12 and Appendix~B]{scalar}. We specify the changed hypothesis, prove its validity for vectors, and describe how it enters both finite proofs. Until the final limiting argument all covariances are positive definite.

\subsection{A phase constraint that adds over coordinates}

Let $t\ge0$ be the frequency, $q=t^2/(1+t^2)$. For one scalar coordinate write $z=\exp(-x+\ii\theta)$ with continuous phase from zero. Define
\[
 p=\tfrac14\log(1+(1+t^2)\sinh^2 s),\quad
 r_q(v)=\sqrt{\frac{q(\e^{4v}-1)}{1+(1-q)(\e^{4v}-1)}},\quad
 j(x)=\tfrac12(1-\e^{-4x}).
\]
Taking the modulus and argument in \eqref{transform} gives $0\le p\le x$ and
\begin{align*}
 |\theta|&=\Phi(x,p,q):=\int_0^p r_q(v)\dd v+(x-p)r_q(p),\\
 tx'&=qL(x,p),\qquad L(x,p)=j(p)+2(x-p)\e^{-4p}.
\end{align*}
Indeed $r_q(p)=t|\tanh s|$. The scale part of the phase has derivative $r_q(p)$ with respect to $p$ at fixed $t$, and the mean part adds $(x-p)r_q(p)$ in the same direction. For the modulus, $tp'=qj(p)$ and $t(x-p)'=2q(x-p)\e^{-4p}$.

For a vector source sum the coordinate attenuations to obtain $x$, the phases to obtain $\theta$, and the values of $L$ to obtain $u$. Thus $tx'=qu$. Write $\alpha$ for the distance of $\theta$ from $2\pi\mathbb Z$ and $G_q(x)=\Phi(x,x,q)$. Since $\partial_p\Phi=(x-p)r'_q(p)\ge0$ and $\partial_pL=-8(x-p)\e^{-4p}$, convexity of $G_q$ and concavity of $j$ give
\begin{equation}\label{basic}
 \alpha\le G_q(x),\qquad j(x)\le u\le2x .
\end{equation}
Both functions vanish at zero. The scalar refinement in \cite{scalar} bounds $p$ below and then bounds $L$ above. A single scalar $p$ is unavailable for a vector. Instead we bound the sum of the deficits $2x-u$.

\begin{lemma}\label{velocity}
Let $r>0$, $q_+\in[0,1]$, $\beta,\mu\ge0$. Suppose
\begin{equation}\label{support}
 2x-L(x,p)+\mu x\ge\beta\Phi(x,p,q_+)
 \quad(0\le p\le r,\ x\in\{p,r\}).
\end{equation}
A vector source with $x\le r$, $q\le q_+$ and $\alpha\ge l$ satisfies
$u\le2x-(\beta l-\mu r)$.
\end{lemma}
\begin{proof}
For fixed $p$ both sides of \eqref{support} are affine in $x$, so the inequality holds for $p\le x\le r$. Apply it separately to every coordinate and add. The sum of the right sides dominates $\beta\alpha$ by monotonicity in $q$ and the triangle inequality. The total added term on the left is at most $\mu r$.
\end{proof}

Here is the finite construction in \texttt{three/vector.h} and \texttt{four/grid.h}. Round the upper endpoints for $x,q$ outwards to reusable values $r,q_+$, checking the inequalities after rounding. For each of 39 positive choices of $\mu$ near $0.003\cdot1.22^i$, $0\le i\le38$, take 400 cells in $p$ with endpoints near $r(j/400)^2$. Only their ordering and coverage are needed. At $x=p$ and $x=r$ the derivatives in $p$ of the two left sides are respectively $2-2\e^{-4p}+\mu$ and $8(r-p)\e^{-4p}$. Both right sides increase. Take the lower bound at the left endpoint divided by the upper bound for $\Phi$ at the right endpoint. If rounding gives a negative quotient, take zero, which is always admissible. On the first cell at $x=p$, with right endpoint $h$, use $\mu h/G_{q_+}(h)$ by convexity instead. For each $\mu$ take the minimum over both tests on all cells. Use the largest certified deficit $\beta l-\mu r$ or zero. Zero angle or frequency requires no refinement.

\subsection{The integral correction}

Now $z_i=\exp(-x_i+\ii t_i)$ denotes the transform of source $i$, with $t_i$ a signed folded angle. Write $m=n^{-1}\sum_i z_i$ and put
\[
 X=\sum_i x_i,\quad R=\e^{-X},\quad
 T=\sum_i t_i,\quad J=\sum_i j(x_i),\quad
 U=\sum_i u_i,\quad V=2\sum_i\e^{-4x_i}u_i .
\]
In these variables $tX'=qU$, $tJ'=qV$. For $k=0.0778$, $C=1+k$ use
\begin{align}
 W&=-b_0(1-R)+w_0(X)+qw_1(X)+qJw_2(X)+q(1-q)w_3(X),\notag\\
 \mathcal B&=k+(1-2q)W+2q(1-q)W_q+qUW_X+qVW_J.\label{correction}
\end{align}
We verify
\begin{equation}\label{target}
 \mathcal B+\Re m^n-CR\cos T\ge0 .
\end{equation}
The transform of one labelled draw is $m$ because its index distinguishes disjoint components. Thus integrating \eqref{target} gives $CD-\lab\ge0$. Indeed
$\mathcal B-k=(1+t^2)\frac{\mathrm d}{\mathrm dt}[tW/(1+t^2)]$, whose integral against $\nu$ vanishes by boundedness of $W$. Only $X,J,q$ are differentiated.

Each $w_i$ is a cubic Hermite interpolant. The 17 knots, function values and slopes are exact decimals in \texttt{anc/splines.json} and the parameter headers in \cite{code}. For $n=3$ take $b_0=0.06681540954$. The five interior knots from $2.35$ through $4$ have revised data. For $n=4$ take $b_0=0.064$ and the original table with $w_2=0$. Extend the four functions constantly above $4.5$ by $(0,0.064,0,0)$ and $(0,0.041,0,0)$ respectively. The derivatives there are zero.

\subsection{Verifying the change of feasible region}

On any frequency interval the constraints use $q_+$, so we may hold $x_i,t_i,u_i$ fixed when checking the cubic in $q$ in \eqref{correction}. At Bernstein index $i$ take the triple of endpoints with the upper endpoint occurring $i$ times. Write $a,b,c$ for the mean, the average of the pairwise products, and the product of the triple. These are the coefficients of $q,q^2,q^3$ in the cubic Bernstein basis. With $s=(1,1,J,1)$ put
\[
 F=(1-2a,3a-4b,3a-4b,3a-9b+6c),\qquad G=(a,b,b,b-c).
\]
The coefficient of $\mathcal B$ is $P+\sum d_i u_i$ with
\begin{align*}
 P&=k-b_0(1-2a)(1-R)+\sum_{\ell=0}^3 F_\ell w_\ell s_\ell,\\
 d_i&=-b_0 aR+\sum_{\ell=0}^3 G_\ell w'_\ell s_\ell+2b w_2\e^{-4x_i}.
\end{align*}
It suffices to bound all four coefficients after adding the remaining terms in \eqref{target}. The endpoint of the velocity interval to use is determined by the sign of $d_i$.

\paragraph{Three sources.}
On $2^{-17}\le X\le4.5$ sort the $x_i$ and enclose $X,q$, the three attenuations and the three absolute folded angles in intervals. Test the four sign patterns up to conjugation. If $G_{q_+}(a)<\alpha_-$ then $x>a$ by \eqref{basic}. This is a lower bound on the attenuation itself. With left attenuation endpoint $l$ after tightening, reduce the certified deficit $z$ from Lemma~\ref{velocity} if necessary so that $0\le z\le2l-j(l)$. Then
\[
 j(x)\le u\le2x-z
\]
has ordered endpoints throughout the box because $2x-j(x)$ increases. The upper endpoint is affine with slope two and zero Taylor remainder.

This is exactly the information about the upper endpoint needed by the linearization in \cite[Appendix~B, Sections B.3--B.5]{scalar}. In particular, choosing the endpoint by the sign at the center costs at most $(\rho_d-|d_0|)_+$ times the supremum of the endpoint gap if $|d-d_0|\le\rho_d$. The code uses the chosen sign times the enclosed center value in place of $|d_0|$ to allow for its rounding. All derivatives of $J$ and the estimates for the complex mean and product are unchanged. The small-$X$ argument uses only the first spline piece and \eqref{basic}. The large-$X$ argument uses only the constant extension, \eqref{basic} and the phase bound $|\theta|\le tx$, which adds over coordinates. The tail program rechecks all four angular ranges of \cite[Appendix~B]{scalar}.

\paragraph{Four sources.}
Here $d_i$ has a common value $d$. We use the separation and interpolation of \cite[Sections~5--9]{scalar}. Briefly, subtract linear functions of $\sum(1-\Re z_i)$, $\sum\Im z_i$ and $T$ from the mean and cosine terms and add them back source by source. The mean term minus a linear function is harmonic in its two arguments, so a rectangle minimum is controlled by its boundary. Linear lower bounds in the attenuation for the individual source terms can then be summed at fixed $X$. The program checks the proposed bounds on all interpolation vertices with the disk errors of \cite[Section~7]{scalar}. The new issue is the upper velocity when $d<0$.

Write $x_i$ here for a radial knot, $h_i$ for its angular height and $K_i$ for its number of angular subintervals. A point using vertex $(i,j)$ with positive weight satisfies
\[
 x\le x_{i+1},\qquad
 \alpha\ge \frac{(j-1)_+}{K_i}\min(h_{i-1},h_i,h_{i+1}),
\]
omitting missing heights and using the last knot for a missing right neighbor. Indeed the same fraction of the interpolated height is used on each of the two radial knots before angular interpolation. Apply Lemma~\ref{velocity} with these limits. Each resulting $z_{ij}$ bounds the \emph{same} actual deficit from below. Hence for the interpolation weights $\lambda_{ij}$,
\[
 \sum_{i,j}\lambda_{ij}(2x_i-z_{ij})
 =2x-\sum_{i,j}\lambda_{ij}z_{ij}\ge u .
\]
Increasing a vertex upper value to at least $j(x_i)$ preserves this bound. For the lower value use concavity of $j$. This replaces the scalar interpolation lemma of \cite[Section~8]{scalar}. The remaining separation, endpoint interpolation and small- and large-$X$ bounds use \eqref{basic} alone as source constraints.

\paragraph{Coverage and arithmetic.}
The three-source driver checks that its 78 jobs cover each of 16 spline pieces times 1024 dyadic frequency cells exactly once. The four-source driver covers 16 pieces, four quarters in $q$, and three cases for the distinguished source (absent or either sign), giving 192 jobs. The complete middle checks visited $18\,040\,110$ boxes and $54\,756$ outer boxes respectively. The endpoint checks also succeeded.

The verifiers use the alternate ball arithmetic of \cite{code}, described in \cite[Section~12]{scalar}. They evaluate the exponential by degree 20 after division by 32, and sine by degree 21 at a quarter angle followed by angle doubling. For the phase integral, seven hyperbolic and four circular half-angle reductions leave squared series arguments at most $0.01$. The degree-ten series in these arguments have tails below $2\cdot10^{-22}$. The new cell divisions and final deficits use outward bounds. In four sources the linear tests retain the $10^{-7}$ allowance of \cite[Section~12]{scalar}, since the new upper velocities are bounded by $2x$ up to the endpoint rounding allowance.

This proves \eqref{target} for the two source counts. For singular laws add independent $N(0,\epsilon I)$ noise to each observation and leave the labels unchanged. Convolution contracts each distance. As $\epsilon\downarrow0$ the reverse limit inequality follows by weak convergence tested against continuous functions with values in $[0,1]$, which recover total variation by regularity. This proves Proposition~\ref{middle} and completes Theorem~\ref{main}.

\section{Reproducibility}

The source archive includes a rational check of the path constants, the spline tables and the run transcript. The full C++17 programs are pinned in \cite{code}. From that directory run
\begin{verbatim}
python3 anc/constants.py
python3 audit/ancillary.py
OMP_NUM_THREADS=8 bash two/run.sh
python3 check.py -j 8
\end{verbatim}
The reference platform was Linux x86-64 with GCC 15.2.0, OpenMP, MPFR and GMP. The count of visited boxes can vary. Successful coverage and the inequalities at the leaves are the acceptance criteria.

A second two-source run widened arithmetic allowances, changed the integration mesh and branching weights, and increased the pure density curvature allowance. It visited $1\,780\,563$ boxes for the last assertion of Lemma~\ref{finite}. Separate numerical checks used direct convolution, an alternative quadrature for $M$, corners of Taylor boxes, and evaluations of \eqref{target} on vector inputs. These numerical tests can detect errors. The proof uses the enclosure runs and has not been formalized.

\clearpage
\section*{Acknowledgments}
Anthropic's Claude contributed the ordered-coordinate argument, the phase constraint, initial verification programs and a draft. OpenAI's Codex assisted with the proof review, correction of the second-derivative estimate, verification programs, computations and writing.


\begin{thebibliography}{9}
\small\raggedright\setlength{\itemsep}{2pt}
\bibitem{ep} Evidence Press, \href{https://evidencepress.org/releases/resampling-homogenisation-constants/}{\emph{Resampling heterogeneous experiments: sharp amplification constants and high-signal error asymptotics}}, version 0.1.0-candidate, 16 November 2026.
\bibitem{ber} A. Kontorovich, \href{https://arxiv.org/abs/2601.04079v3}{\emph{TV homogenization inequalities}}, arXiv:2601.04079v3 (2026).
\bibitem{tv} A. Kontorovich, \href{https://arxiv.org/abs/2604.03882v1}{\emph{A homogenization principle for total variation}}, arXiv:2604.03882v1 (2026).
\bibitem{fd} A. Kontorovich, \href{https://arxiv.org/abs/2610.31164v1}{\emph{A local-to-global principle for $f$-divergence homogenization}}, arXiv:2610.31164v1 (2026).
\bibitem{scalar} C. D. Long, \href{https://hexagonmath.org/2612.05537v1}{\emph{The sharp Gaussian homogenization constant}}, Hexagon 2612.05537v1 (2026).
\bibitem{code} C. D. Long, \href{https://github.com/long-mathematics/poisson-binomial-comparison/tree/54fff750205106c037a6eb654586fa831b6964e1/research/homogenization/gaussian/vectors}{\emph{Gaussian vector certificates}}, programs, spline tables, audit and transcripts, GitHub, revision \texttt{54fff7502051}, 3 January 2027.
\bibitem{prekopa} A. Pr\'ekopa, \href{https://rutcor.rutgers.edu/Prekopa/pdf/SCIENT2.pdf}{On logarithmic concave measures and functions}, Acta Sci. Math. (Szeged) \textbf{34} (1973), 335--343.
\bibitem{trap} L. N. Trefethen and J. A. C. Weideman, \href{https://doi.org/10.1137/130932132}{The exponentially convergent trapezoidal rule}, SIAM Rev. \textbf{56} (2014), 385--458.
\bibitem{yu} Y. Yu, \href{https://arxiv.org/abs/1106.5241v1}{\emph{The shape of the noncentral $\chi^2$ density}}, arXiv:1106.5241v1 (2011).
\end{thebibliography}
\end{document}